\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Standing data}
\newcommand{\st}{\operatorname{st}}
\newcommand{\en}{\operatorname{en}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\ord}{\operatorname{ord}}
\begin{document}
\title[A residue obstruction for the pair $(75,125)$]{A residue obstruction for the family $F_2$ with $(m,n)=(3,5)$:\\ the degree pair $(75,125)$ in the plane Jacobian problem}
\author{David Niedbala Giraudin}
\address{Independent researcher, France}
\thanks{ORCID: 0009-0009-1526-1178}
\date{19 November 2026}
\begin{abstract}
Guccione, Guccione and Valqui list the possible shapes of a counterexample to the plane
Jacobian conjecture of small degree; the first shape of maximal degree $125$ is the
family $F_2$ with $(m,n)=(3,5)$, of degrees $(75,125)$. We show that no standard
$(3,5)$-pair of this shape exists. The proof combines three results of
Guccione--Guccione--Valqui with the residue theorem on a generic fibre of $P$: on such a
fibre the form $y^2Q\,dQ$ has no residue along the left side of the Newton polygon, while
its residues along the right side add up to a quantity that cannot vanish.
All statements are proved relative to the cited results; the exact computations are
reproduced by an ancillary script. The argument has not yet been examined by specialists.
\end{abstract}
\maketitle

\section{Statement}
Throughout, $K$ is an algebraically closed field of characteristic zero, $L=K[x,y]$, and
$[P,Q]=P_xQ_y-P_yQ_x$. We use the notation of \cite{GGV1} (Guccione--Guccione--Valqui): for a weight $(\rho,\sigma)$,
$v_{\rho,\sigma}$ is the weighted degree, $\ell_{\rho,\sigma}$ the leading form, and
$\st_{\rho,\sigma}$, $\en_{\rho,\sigma}$ its end points. \emph{Standard $(m,n)$-pairs}, their
\emph{regular corners} and their \emph{starting triple} are defined in
\cite[Definitions 4.3, 5.5, 6.2]{GGV1}.

\begin{hypothesis}\label{data}
$(P,Q)$ is a standard $(3,5)$-pair in $L$ with $[P,Q]=J\in K^\times$, $\deg P=75$,
$\deg Q=125$, starting triple $\bigl((5,20),(1,0),(5,-1)\bigr)$, and
$(-1,1)<\operatorname{Succ}_P(1,0)<(-1,0)$ as in \cite[Corollary 5.21(4)]{GGV1}.
\end{hypothesis}
By \cite[Theorem 2.20 and Sections 5--6]{GGV4}, this is the shape (family $F_2$, $j=1$) that a
counterexample of degrees $(75,125)$ produced by \cite[Corollary 5.21]{GGV1} must have; see also \cite{GGHV} for the shapes of smaller degree.

\begin{theorem}\label{main}
There is no pair $(P,Q)$ as in Standing data~\ref{data}.
\end{theorem}

\subsection*{Consequences of the standing data used below}
Put $t:=xy^5$. Adding constants and rescaling $x$, $P$, $Q$ we may assume the following.
\begin{enumerate}[label=(D\arabic*),leftmargin=3em]
\item The support of $P$ lies in $\{(i,j):5i-j\le 15,\ i+j\le 75\}$, that of $Q$ in
$\{5i-j\le 25,\ i+j\le125\}$, and
\[
\ell_{5,-1}(P)=\bigl(x\,h(t)\bigr)^3,\qquad \ell_{5,-1}(Q)=\mu\bigl(x\,h(t)\bigr)^5,\qquad \mu\in K^\times,
\]
with $h\in K[t]$ monic of degree $4$, $h(0)\neq0$; thus $\st_{5,-1}(P)=(3,0)$ and
$\en_{5,-1}(P)=(15,60)$ \cite[Proposition 6.1, Theorem 7.6(2)]{GGV1}. We write $u(t):=t\,h(t)$.
\item Every root of $h$ has multiplicity $1$ or $2$, and $h$ has at least one double root.
Indeed, write $\ell_{5,-1}(P)=x^3\mathfrak p(z)$ with $z=x^{1/5}y$; a root of $h$ of multiplicity
$k$ gives roots of $\mathfrak p$ of multiplicity $3k$. By \cite[Proposition 5.16]{GGV1} some root has
multiplicity $\ge\frac{15}4$, so $k\ge2$ occurs. For any root with $k\ge2$,
\cite[Proposition 5.18]{GGV1} produces a $(3,5)$-pair in $L^{(5)}$ with a regular corner at
$A^{(1)}=(1+k/5,\,k)$. At such a corner, Case~II with several factors is excluded for
$k\in\{3,4\}$ by \cite[Proposition 5.14(4)]{GGV1}, because $\gcd(5+k,k)=1$; Case~III only translates
\cite[Proposition 5.17]{GGV1}; and Case~I is excluded for $k\in\{3,4\}$ by the end point conditions
of \cite[Proposition 5.13]{GGV1}, which have no solution (ancillary script). The same shapes are
recorded in the tables of \cite[Section 5]{GGV4}, where $F_2$, with final corner $(7/5,2)$, is the only
family starting at $(5,20)$ that contains $(m,n)=(3,5)$.
\end{enumerate}

\section{Homogeneous brackets}
Let $N\ge1$ be an integer and $R_\omega:=K[\tau][\omega,\omega^{-1}]$, with the bracket
$\{f,g\}_N:=\omega^{N}(f_\tau g_\omega-f_\omega g_\tau)$. For $s\in\mathbb Q_{>0}$ put
$\nu_s(\tau^a\omega^{-d}):=d-sa$, let $\nu_s(f)$ be the maximum over the monomials of $f$ and
$\ell_s(f)$ the sum of the terms realising it. An element with a single $\nu_s$-value $a$ has the
form $\omega^{-a}F(\sigma)$ with $\sigma:=\tau\omega^{-s}$ and $F\in K[\sigma]$.
\begin{lemma}\label{bracket}
\begin{enumerate}[label=(\alph*)]
\item $\{\omega^{-a}F(\sigma),\omega^{-b}G(\sigma)\}_N=\omega^{N-a-b-s-1}\bigl(aFG'-bF'G\bigr)(\sigma)$.
\item $\nu_s(\{f,g\}_N)\le \nu_s(f)+\nu_s(g)+s+1-N$, with equality if and only if
$\{\ell_s f,\ell_s g\}_N\ne0$.
\item If $\{f,g\}_N=c\in K^\times$, then $\Sigma_s:=\nu_s(f)+\nu_s(g)+s+1-N\ge0$ for every $s$;
if $\Sigma_s>0$ then $aFG'=bF'G$ for the leading forms, and if $\Sigma_s=0$ then $aFG'-bF'G=c$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) is a direct computation; (b) and (c) follow from (a) by comparing $\nu_s$-values.
\end{proof}
The plane enters through $(\tau,W):=(t-\theta,\,y)$ for $\theta\in K$: since
$dx\wedge dy=y^{-5}\,dt\wedge dy$, one has $[f,g]=\{f,g\}_5$ with $\omega=W$, and
$P=\sum_{d\le15}f_d(t)\,W^{-d}$ with $f_{15}=u^3$, $Q=\sum_{d\le 25}g_d(t)W^{-d}$ with $g_{25}=\mu u^5$.

\section{The left side}
\begin{lemma}\label{left}
There is $g\in vK[v]$ with $\deg g\le 3$ and $v^2\mid g$ such that
\[
\hat P(z,v):=P\bigl(zv^4+g(v),\,v^{-1}\bigr),\qquad \hat Q(z,v):=Q\bigl(zv^4+g(v),\,v^{-1}\bigr)
\]
are polynomials in $z,v$. Moreover $\hat P$ has total degree $15$, top form $H^3$ with
$H(z,v):=v^5u(z/v)$, $\hat P(z,0)$ has degree $15$ in $z$, and
\[
\hat P_z\hat Q_v-\hat P_v\hat Q_z=-J\,v^2 .
\]
\end{lemma}
\begin{proof}
Apply the flip $\psi_1$ of \cite[Section 8]{GGV1}, so that the weight $(5,-1)$ becomes
$(\rho_0,\sigma_0)=(-1,5)$, with $\st_{\rho_0,\sigma_0}=(60,15)$ and $\en_{\rho_0,\sigma_0}=(0,3)$ for
the flipped $P$. Let $F$ be the element of \cite[Theorem 2.6]{GGV1} for $(\rho_0,\sigma_0)$. As in the proof of
\cite[Proposition 8.1]{GGV1}: if $\st(F)=(1,1)$ then $\en(F)\ne(1,1)$, since $F$ is not a monomial \cite[Remark 2.5]{GGV1}, so $\en(F)\sim\en(P)=(0,3)$ and
$v_{-1,5}(F)=4$ would give $\en(F)=(0,4/5)$, which is impossible; hence $\st(F)\sim(60,15)$,
so $\st(F)=(16,4)=\frac45\cdot\frac13\st(P)$ and $q=5$ in \cite[Corollary 7.4]{GGV1}. That corollary
applies to the flipped pair and to every pair obtained from it by a translation of the
second variable by a Laurent monomial in the first (the form $\ell_{\rho_0,\sigma_0}$, the
degrees $v_{1,1}$, $v_{0,1}$ and $F$ are unchanged). It yields: for every weight between
$(1,-4)$ and $(\rho_0,\sigma_0)$ at which the pair has an edge, the edge form of $P$ is a
$15$th power $R^{15}$. In the original variables: for a weight $(-s,1)$ with $s<4$ carrying an edge with end point $(15,60)$, the form is $(xy^4-\gamma y^{4-s})^{15}$, so $s\in\mathbb Z$, and
$s\ge2$ by the condition on $\operatorname{Succ}_P(1,0)$. The translation $x\mapsto x+\gamma y^{-s}$
removes this edge and leaves the forms of smaller $s$ unchanged
\cite[Proposition 3.9]{GGV1}. After at most two such translations ($s=2,3$) no edge of
weight $(-s,1)$, $s<4$, has end point $(15,60)$. Since the weight $(-4,1)$ lies within a half-turn of $(5,-1)$, the point $(15,60)$ is then still leading for $(-4,1)$ \cite[Remark 2.10, Proposition 3.7]{GGV1}; hence every monomial $x^iy^j$ of the translated $P$
satisfies $j\le 4i$, that is, $x^iy^j=z^iv^{4i-j}$ is a monomial in $z=xy^4$, $v=y^{-1}$. The same holds for $Q$: at a weight where $P$ has an edge, \cite[Proposition 7.3]{GGV1} with $T_0=Q$ gives $[\ell(Q),\ell(P)]=0$ and proportional values, so $\ell(Q)\sim R^{25}$ and the same translation applies; at the remaining weights $(-s,1)$, $s<4$, the values of $P$ and $Q$ are positive, so the leading forms commute \cite[Proposition 1.13]{GGV1} and $\ell(Q)$ is the monomial at $(25,100)$; hence $j\le4i$ on the support of $Q$ by continuity. The degree statements follow
from $5i-j\le15$ in (D1), and the Jacobian from $dx\wedge dy=-v^2\,dz\wedge dv$.
\end{proof}

\section{Places at infinity of a fibre}
Fix a generic $p\in K$ and let $\Gamma_p:=\{\hat P=p\}\subset\mathbb A^2_{z,v}$, with $\bar\Gamma_p$ the
normalisation of its projective closure. Since $H(1,0)=1$, every place $\pi$ of $\bar\Gamma_p$ at
infinity satisfies $v\to\infty$ and $z/v\to\theta$ with $u(\theta)=0$; then $y=v^{-1}\to0$ and
$t=xy^5\to\theta$. So $\pi$ is a branch, at $(\tau,W)=(0,0)$, of $P-p$ regarded in
$K[\tau][W,W^{-1}]$, $\tau=t-\theta$.

\begin{lemma}\label{simple}
Let $P,Q\in R_\omega$ with $\{P,Q\}_N=c\in K^\times$, let $(N,D)$ be one of
$(5,15)$, $(5,12)$, $(5,9)$, $(9,27)$, $(9,21)$ and let $0\le s_*<D/3$. Assume that for all $s$ in
some interval $(s_*,s_*+\varepsilon)$ one has $\ell_s(P)=A'\tau^3\omega^{-D}$ and
$\ell_s(Q)=B'\tau^5\omega^{-5D/3}$ with $A'B'\ne0$. Then $D=3N$ (so the hypotheses cannot hold for the other three pairs), and there is $\kappa\in K[\omega]$
with $\ord_\omega\kappa>s_*$ such that, for $\tau=\kappa(\omega)+\sigma\omega^{D/3}$, both $P$ and $Q$ are
polynomials in $\sigma,\omega$. Every branch $\tau(\omega)$ of $P=p$ with $\ord_\omega\tau>s_*$ has
$\sigma$ bounded; in particular $Q$ is regular along it.
\end{lemma}
\begin{proof}
Let $s_0$ be the supremum of the $s>s_*$ with $\ell_s(P)=A'\tau^3\omega^{-D}$. It is finite, since
otherwise $\tau^3\mid P$ and $\{P,Q\}_N$ would vanish at $\tau=0$. Suppose $s_0<D/3$ and
write $\ell_{s_0}(P)=\omega^{-a}F_P$, $\ell_{s_0}(Q)=\omega^{-b}F_Q$; then $a=D-3s_0>0$, $\deg F_P=3$,
$F_P$ has at least two terms, $b\ge 5D/3-5s_0=\frac53a$ and $\deg F_Q\le 5$ (a monomial of $P$ of $\tau$-degree $>3$, or of $Q$ of $\tau$-degree $>5$, is not leading for any $s>s_*$). By
Lemma~\ref{bracket}(c), either $F_P^{\,b}$ is proportional to $F_Q^{\,a}$, or
$\Sigma_{s_0}=0$ and $aF_PF_Q'-bF_P'F_Q=c$. In the first case degrees give $b=\frac53a$,
$F_P^5\sim F_Q^3$, so $F_P=A'(\sigma-\kappa_0)^3$ with $\kappa_0\ne0$ and $s_0\in\mathbb Z$; the
translation $\tau\mapsto\tau+\kappa_0\omega^{s_0}$ preserves the bracket and the hypotheses, with $s_*$ replaced by $s_0$. The second case requires a monomial pair $(\tau^1,\tau^0)$ or $(\tau^0,\tau^1)$
with integer exponents in $(\ell_{s_0}P,\ell_{s_0}Q)$ together with $\Sigma_{s_0}=0$ and
$b\ge\frac53a>0$; for the five pairs $(N,D)$ this has no solution $s_0<D/3$ (ancillary script).
Hence after finitely many translations $s_0\ge D/3$, so $\nu_{D/3}(P)=0$ and $P\in K[\sigma,\omega]$ with
$P(\sigma,0)$ of degree $3$. Let $b:=\nu_{D/3}(Q)\ge0$. If $b>0$, Lemma~\ref{bracket}(c) gives
$F_P'F_Q=0$ or $-bF_P'F_Q=c$, both impossible; so $b=0$ and $Q\in K[\sigma,\omega]$. Now
$dP\wedge dQ=c\,\omega^{-N}d\tau\wedge d\omega=c\,\omega^{D/3-N}d\sigma\wedge d\omega$ is regular, so
$D\ge3N$; among the five pairs this leaves only $D=3N$, the other three being contradictory. Finally, for every $s$ with $s_*<s<D/3$ other than the finitely many slopes removed by the translations, $\ell_s(P-p)$ is a monomial, so no root $\tau(\omega)$ of $P-p$ has order $s$; at a removed slope $s_0$ the roots of order $s_0$ are those with $\sigma\to\kappa_0$, and the translation moves them to higher order. Hence every root with $\ord\tau>s_*$ has order $\ge D/3$ in the final coordinate, that is, $\sigma$ is bounded.
\end{proof}

\begin{corollary}\label{simpleroots}
At every place of $\bar\Gamma_p$ at infinity lying over a simple root $\theta$ of $u$
(including $\theta=0$), the function $\hat Q$ is regular.
\end{corollary}
\begin{proof}
For small $s$, $\ell_s(P)=u'(\theta)^3\tau^3W^{-15}$ and $\ell_s(Q)=\mu u'(\theta)^5\tau^5W^{-25}$;
apply Lemma~\ref{simple} with $(N,D)=(5,15)$, $s_*=0$.
\end{proof}

\begin{lemma}\label{double}
Let $\theta=c$ be a double root of $h$ and $u(c+\tau)=U\tau^2+O(\tau^3)$, $U\ne0$. Then exactly
one of the following holds.
\begin{enumerate}[label=(\roman*)]
\item $\hat Q$ is regular at every place of $\bar\Gamma_p$ over $c$.
\item After a translation $\tau\mapsto\tau+\kappa_1W+\kappa_2W^2$, with $\sigma=\tau W^{-12/5}$,
\[
\ell_{12/5}(P)=W^{-3/5}\bigl(B\sigma+U^3\sigma^6\bigr),\qquad
\ell_{12/5}(Q)=W^{-1}\,G\Bigl(1+3\varsigma+\tfrac95\varsigma^2\Bigr),\quad \varsigma:=\tfrac{U^3}{B}\sigma^5,
\]
with $BG=-J$ and $G=5\mu B^2/(9U)$. There are exactly two places of $\bar\Gamma_p$ over $c$: a
place $\beta_1$ with $\ord_{\beta_1}(y)=5$, at which $\hat Q$ has a pole of order $5$ and
$y\hat Q\to -G/5$; and a place $\beta_2$ with $\ord_{\beta_2}(y)=1$, at which $\hat Q$ has a simple
pole and $y\hat Q\to G$.
\end{enumerate}
In case \textup{(ii)}, $G^6=25J^4\mu^2/(81\,U^2)$, and $\kappa_1,\kappa_2,B,G$ do not depend on $p$.
\end{lemma}
\begin{proof}
Work with $f:=P-p$ and $Q$ in $K[\tau][W,W^{-1}]$, $N=5$. For small $s$,
$\ell_s(f)=U^3\tau^6W^{-15}$, $\ell_s(Q)=\mu U^5\tau^{10}W^{-25}$. Let $s_0$ be the first $s$ at
which $\ell_s(f)$ is not a monomial; as $f$ has a nonzero constant term, $s_0\le 5/2$. Put
$a=\nu_{s_0}(f)=15-6s_0$ and $b=\nu_{s_0}(Q)\ge\frac53a$, so that $\Sigma_{s_0}\ge 36-15s_0$.

\emph{$s_0<12/5$.} Then $\Sigma_{s_0}>0$, so $F_P^{\,b}\sim F_Q^{\,a}$, whence $b=\frac53a$ and
$F_P=U^3\mathcal G^3$, $F_Q=\mu U^5\mathcal G^5$ with $\mathcal G$ monic quadratic,
$\mathcal G\ne\sigma^2$. If $\mathcal G=(\sigma-\kappa)^2$, then $s_0\in\{1,2\}$ and we translate by
$\kappa W^{s_0}$ and start again. If $\mathcal G$ has two distinct roots and $s_0\in\{1,2\}$,
translating to either root gives the situation of Lemma~\ref{simple} with $N=5$,
$D=15-3s_0\in\{12,9\}$, $s_*=s_0$, which is contradictory. Otherwise $\mathcal G=\sigma^2-\kappa$
with $2s_0\in\{1,3\}$; with $W=\omega^2$ one has $\{\cdot,\cdot\}_{5}=\frac12\{\cdot,\cdot\}_{9}$, and
translating to $\tau=\sqrt\kappa\,\omega^{2s_0}$ gives the situation of Lemma~\ref{simple} with
$N=9$, $D=30-6s_0\in\{27,21\}$, $s_*=2s_0$. For $D=21$ this is contradictory; for $D=27$ it gives (i), the six roots of $f$ with $\tau\to0$ being those near $\pm\sqrt\kappa\,\omega$, exchanged by $\omega\mapsto-\omega$.

\emph{$s_0=12/5$.} The only lattice point on the edge is $\tau W^{-3}$, so $F_P=B\sigma+U^3\sigma^6$,
$a=3/5$. If $b>1$, proportionality $F_P^{\,b}\sim F_Q^{\,a}$ is impossible by degrees; so $b=1$,
$\Sigma_{s_0}=0$ and $\frac35F_PF_Q'-F_P'F_Q=J$ with $F_Q=G+E\sigma^5+D\sigma^{10}$, whose unique
solution is $E=3U^3G/B$, $D=9U^6G/(5B^2)$, $BG=-J$. Comparing $D$ with the coefficient
$\mu U^5$ of $\tau^{10}W^{-25}$ gives $G=5\mu B^2/(9U)$, hence $B^3=-9JU/(5\mu)$ and the value of
$G^6$. For $s>12/5$ the leading terms are $B\tau W^{-3}$ and $GW^{-1}$, with $\Sigma_s=0$; the next
edge of $f$ can only end at the constant term, at $s=3$, where Lemma~\ref{bracket}(c) forces
$\ell_3(Q)=GW^{-1}$. Thus the roots $\tau(W)$ of $f$ with $\tau\to0$ are five conjugate roots of
order $12/5$, forming one place $\beta_1$ on which $\sigma^5\to-B/U^3$ and
$WQ\to G(1-3+\frac95)=-G/5$, and one root of order $3$, the place $\beta_2$, on which $WQ\to G$.

\emph{$12/5<s_0\le5/2$.} For $s_0<5/2$ there is no lattice point on such an edge. For $s_0=5/2$ one has $a=0$ and $\Sigma_{s_0}=b-\frac32\ge0$, and Lemma~\ref{bracket}(c) gives $F_P'F_Q=0$ or $b=3/2$ and
$-\frac32F_P'F_Q=J$, both impossible since $\deg F_P=6$.
\end{proof}

\section{Two double roots}
\begin{lemma}\label{carrier}
If $h=(t-c_1)^2(t-c_2)^2$ with $c_1\ne c_2$, then $c_1^2-3c_1c_2+c_2^2=0$. In particular
$c_1^2+c_2^2\ne0$.
\end{lemma}
\begin{proof}
In $K(t)((y))$ let $C:=uy^{-5}(1+\cdots)$ be the cube root of $P$, and recall
$[a(t)y^\alpha,b(t)y^\beta]=(\beta a'b-\alpha ab')y^{\alpha+\beta+4}$. From $3C^2[C,Q]=J$ we get
$[C,Q]=\frac{J}{3u^2}y^{10}(1+\cdots)$. If $R=Q-\sum\lambda_iC^i$ has leading term $b(t)y^\beta$
with $\beta<11$, then $\beta u'b+5ub'=0$, so $b=\lambda u^{-\beta/5}$; as $u$ has a simple zero at
$0$ and $b\in K(t)$, $5\mid\beta$ and the term is removed by subtracting $\lambda C^{-\beta/5}$.
Hence there are $\lambda_{5},\dots,\lambda_{-2}\in K$ with
$Q-\sum_{i=-2}^{5}\lambda_iC^i=\varphi(t)y^{11}+\cdots$, $\varphi\in K(t)$, and
\[
5u\varphi'+11u'\varphi=\frac{J}{3u^2}.
\]
A rational solution has poles only at the roots of $u$, of order $3k-1$ at a root of multiplicity
$k\le2$, and is $O(t^{-11})$ at infinity. So
$\varphi=(a_0+a_1t)\,t^{-2}(t-c_1)^{-5}(t-c_2)^{-5}$, and eliminating $a_0,a_1$ from the resulting
polynomial identity gives $c_1^2-3c_1c_2+c_2^2=0$ (ancillary script). If moreover
$c_1^2=-c_2^2$, then $c_1c_2=0$, a contradiction.
\end{proof}

\section{Proof of Theorem~\ref{main}}
On $\bar\Gamma_p$ consider the meromorphic forms
\[
\omega_1:=v^{-1}\,d\hat Q,\qquad \omega_2:=v^{-2}\,\hat Q\,d\hat Q .
\]
\emph{Finite points.} They are regular where $v\ne0$. The points of $\Gamma_p$ with $v=0$ are the
$(z_0,0)$ with $\hat P(z_0,0)=p$; for generic $p$, $\hat P_z(z_0,0)\ne0$, so $v$ is a local
parameter and, by Lemma~\ref{left}, $d\hat Q=-J\,v^2\hat P_z^{-1}\,dv$ on $\Gamma_p$. Hence
$\omega_1,\omega_2$ are regular at these points.

\emph{Places at infinity.} There $y=v^{-1}$ vanishes, so $\omega_j=y^j\hat Q^{j-1}d\hat Q$ is regular
wherever $\hat Q$ is regular. By Corollary~\ref{simpleroots} and Lemma~\ref{double}, $\hat Q$
has poles only at the places $\beta_1,\beta_2$ over the double roots $c$ of $h$ that are in case
\textup{(ii)}; there, writing $\omega_2=(y\hat Q)^2\,d\hat Q/\hat Q$,
\[
\Res_{\beta_1}\omega_2+\Res_{\beta_2}\omega_2=-5\Bigl(\frac{G}{5}\Bigr)^2-G^2=-\frac65\,G^2,
\qquad
\Res_{\beta_1}\omega_1+\Res_{\beta_2}\omega_1=-5\Bigl(-\frac G5\Bigr)-G=0 .
\]
\emph{Conclusion.} By the residue theorem, $\sum_c G_c^2=0$, the sum being over the double
roots in case (ii). If there is no such root, $\hat Q$ has no pole on $\bar\Gamma_p$ and is
constant on each component, whereas $dQ$ has no zero on the affine curve $\{P=p\}$ because $[P,Q]=J\ne0$. If there is
exactly one, $G_c=-J/B\ne0$, a contradiction. By (D2) the only remaining possibility is
$h=(t-c_1)^2(t-c_2)^2$ with both roots in case (ii) and $G_{c_1}^2=-G_{c_2}^2$. Then
$G_{c_1}^6=-G_{c_2}^6$, and Lemma~\ref{double} gives $U_1^2=-U_2^2$, where
$U_k=c_k(c_1-c_2)^2$; thus $c_1^2+c_2^2=0$, contradicting Lemma~\ref{carrier}. \qed

\section{Scope}
\begin{itemize}[leftmargin=2em]
\item \textbf{Proved here, relative to the cited results:} Theorem~\ref{main}. The inputs are
(D1), (D2) and \cite[Theorem 2.6, Corollary 7.4, Propositions 5.13--5.18]{GGV1}, as indicated.
\item \textbf{Verified by exact computation:} the bracket formula, the solution of the
terminal bracket equation and the two residue sums, the formula for $G^6$, the arithmetic
exclusions in (D2) and in Lemmas~\ref{simple} and~\ref{double}, and the elimination in Lemma~\ref{carrier}
(ancillary file \texttt{verify\_residue.py}, in the folder \texttt{anc}; it uses SymPy).
\item \textbf{Not claimed:} a statement on the plane Jacobian conjecture itself, or on other
shapes of degree $\ge125$. Whether a counterexample of degrees $(75,125)$ is excluded
unconditionally depends on the reduction to standard pairs in \cite{GGV1,GGV4}.
\item \cite[Proposition 7.3 and Corollary 7.4]{GGV1}, on which Lemma~\ref{left} rests, are stated in \cite{GGV1} with the indication that their proofs mimic those of Proposition 7.1 and Corollary 7.2; they are applied here to Laurent translates, as in \cite[Section 8]{GGV1}. \item The argument has been checked only by the author with AI assistance (Claude, Anthropic); it has not been validated by professionals.
\end{itemize}

\end{document}